\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\hypersetup{
  pdftitle={Sharp mean exceedance for two-valued Bernoulli weights},
  pdfauthor={Robert Barritz},
  pdfsubject={Provisional preprint, Version 0.5}
}
\newtheorem{theorem}{Theorem}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\norm}[1]{\lVert#1\rVert_2}
\allowdisplaybreaks[1]
\PaperTitle{Sharp mean exceedance for\\two-valued Bernoulli weights}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{0.5}
\PaperEditionDate{22 December 2026}

\begin{document}
\PaperTitleBlock
\begin{abstract}
For a sum of independent Bernoulli variables of common bias \(p\), with
at most two positive weight values and a repeated maximum weight, the probability
of reaching the mean is at least \((67/64)p\) for \(0<p\le 1/3\).
The same bound holds for strict exceedance when \(0<p<1/3\). The factor
is optimal, and no bound on either multiplicity is needed. Strict equality occurs
only at \(p=1/4\) with four equal weights. Near equality the normalized
weight vector is close to that configuration. A related bound allows a
repeated block and a diffuse remainder of arbitrary weight values.
The proof combines conditional tail estimates with exact checks of two
finite covers.
\end{abstract}
\PaperAssuranceStatus{Both theorems remain provisional. Two exact arithmetic
programs check the finite covers. A Lean 4.19 proof of both theorem
statements passed a fresh local rebuild of all 1,277 project modules
against pinned precompiled public dependencies. The support includes
selected source and saved checks, but omits a private normal-approximation
adaptation needed for full replay. No qualified human mathematical
examination is recorded.}

\section{Introduction}

Let \(B_1,\ldots,B_N\) be independent Bernoulli variables of common bias
\(p\), and let \(S=\sum_{j=1}^N w_j B_j\), with \(w_j>0\) and
\(\sum_j w_j=1\). Write \(F(p)=\Prob(S\ge p)\) and \(J(p)=\Prob(S>p)\).
Milojevi\'c and Sudakov~\cite{ms} conjectured that \(F(p)\ge p\) holds for every
weight vector when \(0<p\le1/3\). Liu's recent preprint~\cite[Theorem 1.1]{liu} gives this
bound through \(1/3\), and the strict counterpart below \(1/3\), with
a classification of equality at the benchmark \(p\).

A repeated maximum creates a different extremal question. How far above
\(p\) must the success probability stay, uniformly over the multiplicities?
We determine the answer for two weight values and describe the configurations
close to equality. The four-equal calculation underlying our constant
already appears in a binomial tail comparison of Pinelis~\cite{pinelis}.
It also gives the limiting \(3/256\) additive surplus in the bounded-support
result of~\cite{surplus}. The additive and multiplicative guarantees
differ by \(3p/64-3/256\) when both theorems apply, so the additive
bound is stronger for \(p<1/4\) in their common domain.
The earlier two-class results~\cite{tv7,k8} cover a bounded smaller class
at the benchmark \(p\), including a unique maximum. Wen and
Lv~\cite[Theorem 8.1]{wenlv} obtain a positive gain above a shifted
threshold for comparable top weights for \(0<p\le1/4+\eta\) with a sufficiently small gain parameter \(\eta>0\).
Fan and Chen~\cite[Corollary 5.2]{fanchen} give stability toward a
single-coordinate event for \(p\le1/4\). The stability below concerns
the weight direction at the sharp four-coordinate configuration.

For a nonzero nonnegative vector \(u\), define
\[
  \lambda(u)=\frac{\sum_j u_j^3}{\norm{u}^3},\qquad c=\frac{67}{64}.
\]
Zero coordinates can be deleted or used as padding.

\begin{theorem}\label{thm:main}
Each of the following conditions on \(w\) suffices for
\[
   F(p)\ge cp\quad (0<p\le1/3), \qquad
   J(p)\ge cp\quad (0<p<1/3).
\]
\begin{enumerate}
\item There are at most two distinct positive weight values and the
      maximum occurs at least twice.
\item \(\lambda(w)\le 1/\sqrt{20}\).
\item \(w\) consists of \(m\ge2\) copies of \(a>0\) and a nonzero
      remainder \(b\) with \(\lambda(b)\le1/\sqrt{24}\).
\end{enumerate}
Equality occurs only for \(J\) at \(p=1/4\) with four equal positive
weights, up to permutation and zero padding. The weak infimum of \(F(p)/p\)
is \(c\) even when condition~1 is required to have two distinct values.
\end{theorem}

\begin{theorem}\label{thm:stability}
Under any condition of Theorem~\ref{thm:main}, let \(H=F\) for
\(0<p\le1/3\), or \(H=J\) for \(0<p<1/3\). Put \(e=H(p)/p-c\).
If \(0\le e\le10^{-7}\),
then, after sorting \(w\) in decreasing order and padding with zeros,
\[
 0\le p-\frac14\le e,\qquad
 \left\|\frac{w}{\norm w}-(1/2,1/2,1/2,1/2,0,\ldots)\right\|_2\le24e .
\]
\end{theorem}

For four equal weights at \(p=1/4\), strict success requires at least two
hits. Its probability is \(67/256\). The challenge is to give a matching
lower bound as the two multiplicities and the ratio of their weights vary.
For large blocks we condition on the number of hits in the repeated
block and control the other weights by their normalized third moment.
A separate tail argument handles the large-ratio region close to four
equal weights. What remains has bounded class sizes. Each outcome is
then an affine function of the mass of one class, so its winning status
can change only at an explicit rational crossing. This yields two exact
covers, one for the conditional probability bounds and one for the
remaining two-class weights. Section~\ref{sec:stability} extracts stability
from the few parts of the argument that can approach the sharp value.

\section{Tail bounds and the repeated block}\label{sec:analytic}

Write \(q=1-p\), and let \(Z=(S-p)/(\sqrt{pq}\norm w)\). Its fourth
moment is
\[
 \kappa=\E Z^4=3+\frac{1-6pq}{pq}\,\eta,
 \qquad \eta=\frac{\sum_j w_j^4}{\norm w^4}.
\]
Following Veraar~\cite[Proposition 2.3]{veraar}, if \(v=\E Z_+^2\) and \(s=\E Z_+=\E Z_-\),
interpolation gives \(\kappa\ge [v^3+(1-v)^3]/s^2\).
Cauchy's inequality gives \(s^2\le v\Prob(Z>0)\).
Minimizing \([v^3+(1-v)^3]/v=3v-3+1/v\) yields
\(\Prob(Z>0)\ge(2\sqrt3-3)/\kappa\).

\subsection{Small bias and diffuse weights}

Suppose \(p\le1/8\). If \(\eta\le1/6\), then \(1-6pq>0\) and
\(p\kappa\le2p+1/(6q)\le37/84\). It follows that
\[
 \frac{J(p)}p\ge\frac{84(2\sqrt3-3)}{37}>1.053 .
\]
If the maximum \(a\) repeats and \(\eta>1/6\), the inequality
\(\eta\le a^2/\norm w^2\) gives \(\norm w^2<6a^2\). Condition on
hits in two maximal coordinates. When at least one hits, their centered
contribution is at least \((1-2p)a\), and the independent residual has
variance at most \(4pqa^2\). Cantelli's inequality, including ties in
the failure event, gives
\[
 \frac{J(p)}p\ge(2-p)
 \frac{(1-2p)^2}{(1-2p)^2+4pq}\ge\frac{135}{128}.
\]
These estimates cover condition~1. In condition~2, the norm inequality
\(\eta\le\lambda(w)^{4/3}\) gives \(\eta<1/6\).
For condition~3 the remaining case is \(a\le\max_j b_j\).
Set \(t=a^2/\norm b^2\le24^{-1/3}<1/2\). The bound
\[
 \eta\le\frac{24^{-2/3}+mt^2}{(1+mt)^2}\le\frac16
\]
follows from \(6\cdot24^{-2/3}<1\) and
\((6-m)t\le2\) for \(m\ge2\). This settles all small biases.

For \(1/8\le p\le1/3\), use Shevtsova's general Berry--Esseen
bound~\cite[p.~124]{shevtsova}, with constant rounded up to \(0.56\).
The third absolute moment of a centered Bernoulli variable is
\(pq(p^2+q^2)\). Writing \(D(p)=(1-2pq)/\sqrt{pq}\), the bound gives
\[
                 J(p)\ge \tfrac12-0.56D(p)\lambda(w).
\]
The distribution-function bound is valid with the convention \(\Prob(Z\le z)\)
by a right limit if the source uses \(\Prob(Z<z)\). Its complement therefore
estimates the strict tail, including at atoms. When \(\lambda(w)\le1/\sqrt{20}\),
the right side exceeds \(cp+0.003\). Indeed the excess is concave in
\(p\) since \(s^{-1/2}-2s^{1/2}\) is convex decreasing and \(p(1-p)\) is
concave. The endpoint inequalities follow by squaring positive quantities.

Condition~3 reduces to condition~2 when \(m\ge20\). The normalized third
moment of each of the two blocks is at most \(1/\sqrt{20}\), and the sum
of their cubed Euclidean norms is at most the cube of the joint norm.

\subsection{Conditioning on the repeated block}\label{sec:rectangles}

Consider condition~3 with \(2\le m\le19\) and \(1/8\le p\le1/3\).
Let \(Y\sim\Bin(m,p)\) be the number of repeated-block hits and set
\(x=a/(\sqrt{pq}\norm b)\). In row \(Y=i\), strict success asks that the
standardized centered residual exceed \(-z\), where \(z=(i-mp)x\).
Berry--Esseen and Cantelli give the row bound
\begin{equation}\label{eq:row}
 \max\left\{0,\ \Phi(z)-0.56D(p)/\sqrt{24},\
                   \frac{z_+^2}{1+z_+^2}\right\}.
\end{equation}
Here \(\Phi\) is the standard normal distribution function and
\(z_+=\max(z,0)\).

On a rectangle \([\ell,r]\times[A,B]\), first couple the block count
at bias \(\ell\) below the count at bias \(p\), keeping the actual row
probabilities fixed. They increase with \(i\). In this new average, use
\(D(\ell)\) for the error and bound \(z\) below by
\[
 z_i=\begin{cases}
      (i-mr)A,&i\ge mr,\\
      (i-mr)B,&i<mr .
     \end{cases}
\]
For an unbounded right end \(B\) and \(i<mr\) use the row bound zero.
This follows by monotonicity of the true \(\Phi\) and of the Cantelli
term in \eqref{eq:row}. It justifies approximating \(\Phi(z_i)\) only
after making the substitutions.

The exact lower approximation to \(\Phi\) is zero below \(-2\).
On \([-2,0]\) integrate the degree-eight Taylor polynomial for
\(\exp(-t^2/2)\) in the variable \(t^2/2\) and subtract the integral from
\(1/2\), multiplying it by \(0.3990\).
On \([0,2]\) use the degree-seven truncation and add the integral with
factor \(0.3989\). Above 2 use the value at 2. The Taylor remainder has
the required sign on each side. On \([0,2]\) the odd truncation is
positive because the error is at most \(2^8/8!<e^{-2}\).
The factors bound \(1/\sqrt{2\pi}\) in the indicated directions.
The Berry--Esseen error is rounded upward in units of \(10^{-6}\)
by integer square root.

Start with the bias cuts \(1/8,1/4,1/3\) and ratio cuts
\(0,1,2,4,8,\infty\). For each \(m\), compare the rational row average
with \(cr\). If the excess is nonpositive, bisect in both finite
directions, retaining the full ray when the upper ratio is infinite.
The children are closed and cover the parent. Acceptance requires an
excess above \(10^{-7}\). An insufficient positive excess or a required split of a rectangle
already at depth 12 stops the check. There are 6,136 accepted leaves
over 179 starting rectangles, with the single omitted rectangle treated
below.
Every leaf establishes the claimed bound throughout a region of real
parameters. The exact predicates and their replay are given in the support ZIP.

\subsection{The unbounded four-coordinate region}\label{sec:four-large}

The omitted rectangle has \(m=4,\ 1/4\le p\le1/3,\ x\ge8\).
Put \(y=p-1/4\), \(z=4yx\), and
\[
 G(p)=\Prob(\Bin(4,p)\ge2)=6p^2-8p^3+3p^4 .
\]
Since \(G(1/4)=67/256\) and \(G'(p)=12p(1-p)^2\ge27/16\) on this
interval, \(G(p)-cp\ge41y/64\). In the rows with at least two hits,
the positive displacement is at least \(2x/3\). Cantelli bounds the
total loss from these rows by \(G(p)\cdot9/(4x^2)\le11/(12x^2)\).

If \(z\ge3/4\), then \(1/x\le16y/3\) and, since \(x\ge8\),
\(1/x^2\le2y/3\). It follows that
\begin{equation}\label{eq:four-near}
    J(p)-cp\ge \frac{17}{576}y>0 .
\end{equation}
If \(z<3/4\), the one-hit row pays for the loss. Its conditional
success probability exceeds \(0.059\), using
\(\Phi(-3/4)>0.225\) and \(0.56D(1/4)/\sqrt{24}<0.166\).
The Gaussian inequality follows by bounding the integral by
\(0.4\int_0^{3/4}(1-t^2/2+t^4/8)\,dt\).
The one-hit mass is \(4pq^3\ge32/81\), so its contribution minus the
loss of at most \(11/768\) exceeds \(0.008\).

\section{The remaining two-class weights}\label{sec:finite}

Write the two class sizes \(m\le n\). An equal-weight vector may be
split into two classes, and for two equal coordinates the probability
\(p(2-p)\) suffices directly. If \(m\ge20\), condition~2 applies by
combining the norms of the two classes as above. If \(n\ge24\) and
\(m\ge2\), the \(n\)-class supplies the diffuse remainder. If \(m=1\),
the singleton cannot exceed the repeated value under condition~1.
When \(n\ge24\) in this case, the maximum \(a_{\max}\) satisfies
\(\lambda(w)\le a_{\max}/\norm w\le1/\sqrt n\), so condition~2 applies.
It remains to treat
\[
 1\le m\le19,\qquad \max(2,m)\le n\le23 .
\]
Write \(t\) for the total mass of the \(m\)-class. We allow \(0\le t\le T\),
where \(T=1/(n+1)\) when \(m=1\) and \(T=1\) otherwise.
The smaller cap when \(m=1\) is exactly the maximum-weight condition.

Use bias intervals with left and right endpoints \(\ell,r\), starting
with \(1/8,1/4,1/3\). On \(\ell\le p<r\), the probability at bias \(\ell\)
of the event
\begin{equation}\label{eq:fixed-event}
           \frac{it}{m}+\frac{j(1-t)}n\ge r
\end{equation}
bounds \(J(p)\) below. The event is increasing in the Bernoulli bits,
and \(r>p\) gives strict success after the bias comparison. At \(p=r=1/3\)
it bounds \(F(p)\) below. Interior right endpoints are assigned to their
next interval. If \(r\le1/(m+n)\), success of either of two maximal
coordinates suffices at the actual bias, giving \(p(2-p)\).

Otherwise fix \(r\). For each count pair \((i,j)\), the left side of
\eqref{eq:fixed-event} is affine in \(t\). Cut \([0,T]\) at every
interior crossing of this score with \(r\). Between consecutive cuts,
compute the exact probability \(H_0\) of \eqref{eq:fixed-event} under
independent \(\Bin(m,\ell)\) and \(\Bin(n,\ell)\) counts. For a fixed
\(i\) and \(t<1\), the smallest allowed \(j\) is
\[
 \left\lceil\frac{n(r-it/m)}{1-t}\right\rceil
\]
with empty or full tails included as appropriate. Each open interval
has a constant winning set. At a cut the weak event contains the winning
sets from both neighbors, since the score inequality is closed.
The corresponding one-sided containment holds at \(t=0,T\).
A tie holding throughout a cell belongs to its winning set.

For example, let \(m=n=2\), \(r=1/4\) and \(\ell=1/5\).
At \(t=1/2\), the count pairs \((1,0)\) and \((0,1)\) cross in opposite
directions. The winning probability on either neighboring interval
is \(241/625\), whereas the weak event at the cut has probability
\(369/625\). The two tied pairs contribute equal masses. The weak event contains
both pairs at the cut, while the strict event contains neither. For the strict inequality at
the fixed threshold \(r\), the probability at this cut is \(113/625\).

First compare \(H_0\) with \(cr\).
\begin{enumerate}
\item If \(H_0>cr\), acceptance requires \(H_0>cr(1+10^{-7})\).
      A positive excess of at most \(10^{-7}cr\) stops the check.
      The accepted estimate applies to the endpoints by weak containment.
\item If \(H_0\le cr\), use the following fallback when \(\ell\ge1/4\)
      and \(m+n\ge4\). Select the four largest coordinates at the
      midpoint. Keep those four indices fixed and check there that every
      pair has score at least \(r\). Those pair types are among the
      crossing types used to cut the cell, so the inequalities extend
      to its closure. At the actual bias, success of two of the four indices
      gives the lower bound \(G(p)\ge cp\) from
      Section~\ref{sec:four-large}.
\end{enumerate}
The two checkers both decide the fallback at the midpoint. The reference
checker also asserts the endpoint inequalities for those same four
indices and stops if either endpoint test fails.

If the fallback is unavailable or fails in any cell that needs it,
bisect the bias interval and process both children. A required split of a bias interval
already at depth 16 stops the check. The final cover has 2,045 nontrivial
bias intervals and nine intervals using the maximal-coordinate check.
The nontrivial intervals contain 118,637 open class-mass cells.
Together they cover the stated domain in both parameters and complete
the lower bound of Theorem~\ref{thm:main}.

\section{Sharpness and stability}\label{sec:stability}

All bounds above have slack large enough to exclude
\(e=H(p)/p-c\le10^{-7}\), except in
\eqref{eq:four-near} or in the four-index comparison of
Section~\ref{sec:finite}. In particular \(y=p-1/4\ge0\). Since \(F\ge J\), a small excess for
\(F\) gives one for \(J\) at the same bias below \(1/3\). At \(p=1/3\),
the two exceptional bounds also have positive slack exceeding the
small-excess cutoff.

In the first case, \eqref{eq:four-near} and \(p\le1/3\) give
\(y\le192e/17\). The sharper loss bound from \(1/x\le16y/3\) is
\[
   J(p)-cp\ge\frac{41}{64}y-\frac{704}{27}y^2\ge\frac12 y ,
\]
using \(e\le10^{-7}\) in the last step. Thus \(y\le 2e/3\).
If \(u\) is the vector of the four repeated coordinates padded with zeros,
then
\[
 \left\|\frac{w}{\norm w}-\frac{u}{\norm u}\right\|_2
 \le\frac{2\norm{w-u}}{\norm u}
 =\frac{\norm b}{a}
 =\frac{1}{x\sqrt{pq}}\le\frac{16y}{3\sqrt{pq}} .
\]
Sorting can only decrease the distance to the decreasing target.

In the second case, the comparison with \(G(p)\) gives \(y\le64e/123\).
Let \(A_0\) be the total weight of the chosen four and \(a_0\) their
largest weight. Denote the remaining vector by \(b\).
When \(b\) is nonempty, its centered standardized sum \(Z_b\) has
fourth moment at most 3 because \(pq\ge3/16\). Interpolating the first,
second and fourth absolute moments gives
\(\E(Z_b)_+\ge1/(2\sqrt3)\). Applying Cauchy's inequality to
\(((Z_b)_+-1/4)_+\) yields
\[
 \Prob(Z_b>1/4)\ge \left(\frac1{2\sqrt3}-\frac14\right)^2>0.0014 .
\]
If \(a_0+\sqrt{pq}\norm b/4>p A_0\), the event of selecting only
the largest of the four, together with \(Z_b>1/4\), gives an
extra contribution larger than \(pq^3\cdot0.0014>ep\).
This contradicts \(H(p)=cp+ep\) and \(G(p)\ge cp\).
When the remainder is empty, a single hit already gives the
contradiction if \(a_0>pA_0\).
Thus
\[
     \norm b\le \frac{4y A_0}{\sqrt{pq}},\qquad
     a_0\le A_0/4+yA_0 .
\]
The four weights deviate by at most \(3y A_0\) each from \(A_0/4\).
Using the normalization inequality above, their distance, including
the remainder, from the four-equal direction is at most
\(4\sqrt{36+256/3}\,y\le24e\).
The same bound follows in the first case from \(y\le2e/3\).
This proves Theorem~\ref{thm:stability}.

In particular \(e=0\) forces the four-equal weight vector at \(p=1/4\).
Here \(J(p)=67/256\) and \(F(p)=175/256\). For weak sharpness with
two distinct values, take four weights of size \((1-s)/4\) and one
weight \(s>0\), and set \(p=1/4+s\). For sufficiently small \(s\)
even a large hit accompanied by all the remaining small mass falls
short, and two large hits suffice. The probability is \(G(p)\), so
the ratio tends to \(67/64\). The same construction works with the
mass \(s\) divided into 24 equal weights, which satisfies condition~3.

The order of the stability bound is sharp. Take two weights
\(1/4+s/2\), two weights \(1/4-s/2\), and \(p=1/4+s\).
For small \(s>0\) the probability is again \(G(p)\).
The relative excess is asymptotic to \(41s/16\), and the Euclidean
direction error is asymptotic to \(2s\).

\section{Scope, further extensions, and assurance}

\subsection{Scope and further directions}
The strict assertion stops below \(p=1/3\). At that endpoint three
equal coordinates give strict success probability \(7/27\). A repeated
maximum or a substitute such as the diffuseness hypothesis is needed
for a uniform relative gain. For fixed \(p\), take a single weight
\(a=p/2\) and divide the rest equally into \(N\) weights. The residual
converges in probability to \(p(1-a)\), which lies strictly between
\(p-a\) and \(p\). Both success probabilities then tend to \(p\).
An extension to arbitrary remainders with a repeated maximum at
intermediate biases remains open here.

The stability metric is also material. Choose four weights \(s\) and
\(\lceil s^{-6}\rceil\) equal weights of total mass \(1-4s\), and use
\(p=1/4+s\). Given one repeated-block hit, the conditional deficit
is \(4s^2\), while the residual standard deviation is \(O(s^3)\).
Given two or more hits the excess is of order \(s\). Chebyshev's
inequality shows that both probabilities differ from \(G(p)\) by
a term tending to zero as \(s\downarrow0\), even though the four
largest weights have total mass tending to zero.

\subsection{Research standard, status and verification}
Both theorems are candidates under the author's own AI Assisted
Mathematical Research Public Release Standard (AIM-R), version 2.6,
editorial edition 2~\cite{aimr}. The conditional and affine-threshold
arguments justify completeness of the finite covers. Two exact
implementations agree on both covers, and the second computes
weak and strict probabilities at the cuts separately. The written proof uses Shevtsova's Berry--Esseen inequality.
The Lean~4.19 development proves both statements for the original
real-weight probabilities. It uses a sufficient-event finite cover and
a Bernoulli-specific normal-approximation bound with constant \(14/25\),
based on Tyurin's estimate~\cite{tyurin} and an adaptation of the
Lean Berry--Esseen project~\cite{berrylean}. Tyurin's general theorem is outside the formal scope. All 1,277 project
modules were freshly rebuilt locally against pinned precompiled public
dependencies, with only standard axioms in 17 final checks. The author
approved the limited formal scope, excluding illustrative examples and
literature comparisons. The private adaptation required for full Lean
replay is excluded; the report documents the evidence and access limits.
See the \textbf{Theorem and hypothesis map} at
\path{verification/lean/FORMAL_EVIDENCE.json} and
\textbf{Lean rebuild instructions} at
\path{verification/lean/reproduction/README.md} in the support.
The exposition follows the organization and readability guide~\cite{guide}.

\subsection{AI assistance and actual human assessment}
ChatGPT and Codex developed the mathematics, checkers and Lean proofs.
Claude examined the written proof, finite covers and saved Lean evidence.
The author directed the work and retains responsibility for the manuscript
and corrections. No qualified human mathematical
examination or unbriefed human specialist reading is recorded.

\subsection{Tools and computational resources}
The written-proof checks use Python integer and rational arithmetic.
The formal development uses Lean~4.19 and pinned mathlib dependencies.

\subsection{Reproducibility and supporting material}
The accompanying archive, \emph{Sharp mean exceedance for two-valued
Bernoulli weights V0.5 Support.zip}, contains the LaTeX source, exact
arithmetic checkers, selected original Lean sources and audit records.
Begin with \texttt{README.md}. The
\emph{Verification and Reproducibility Report} is at
\path{verification/VERIFICATION.md} in the archive.

\subsection{Reuse and declarations}
Original material is offered under CC0 1.0.
Cited materials retain their respective terms. The private backport
and compiled proof objects are excluded from the support.

\subsection{Comments and Corrections}
Comments, questions and suggested corrections are welcome at
\url{https://tally.so/r/XxVr7O}. Please include the edition and the
relevant statement or page. Released editions are preserved, and
substantive corrections are linked to the versions they affect.

\end{document}